\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Maximal central sections of the regular simplex},
 pdfauthor={Yutong Zhang and Yaoran Yang}}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}
\newtheorem{corollary}[proposition]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\vol}{vol}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Id}{\mathrm{Id}}
\allowdisplaybreaks[1]

\title[Maximal central sections of the regular simplex]{Maximal central sections\\ of the regular simplex}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, Sichuan, China}
\date{}

\begin{document}
\begin{abstract}
Let $\Delta_n$ be the regular $n$-simplex of edge length $\sqrt{2}$.
For $1\le m<n$ and $d=n-m$, we prove that the largest volume of a
central $m$-dimensional section is $\frac{1}{m!}\sqrt{(n+1)/(d+1)}$,
as conjectured by Dirksen. The maximizing planes are spanned by $m$
vertices and the centroid of the opposite face. For fixed codimension,
the relative volume deficit is comparable, uniformly in $n$, to the
distance from the section plane to the family of maximizers in the
Grassmannian metric induced by the Hilbert--Schmidt norm.
We also determine the maximum and all maximizing planes at each
distance $0\le t\le 1/(2\sqrt{(n+1)(n+2)})$ from the centroid.
The section bounds follow from a comparison of radial moments and the
simplex inequality for isotropic constants. We give sharp bounds for
the value of a log-concave density at its barycenter and a planar
counterexample to a functional slicing conjecture of Fradelizi and Mar\'in Sola.
\end{abstract}
\maketitle

\section{Introduction}

Let $\Delta_n$ be the regular simplex of edge length $\sqrt2$ with vertices
$e_1,\ldots,e_{n+1}$ in $\R^{n+1}$. Write $\one=(1,\ldots,1)^\top$ and
denote the centroid by $c$. Thus
\[
 \Delta_n=\bigl\{x\in\R^{n+1}:x_i\ge0,\ \textstyle\sum_{i=1}^{n+1}x_i=1\bigr\},
 \qquad c=\frac{\one}{n+1}.
\]
Fix $1\le m<n$ and put $d=n-m$. A central $m$-dimensional section
is the intersection of $\Delta_n$ with an affine $m$-plane $F$ through
$c$ in $\operatorname{aff}\Delta_n$. We write $\vol_m$ for $m$-dimensional
Euclidean volume and use $|\cdot|$ when the dimension is clear.

\begin{theorem}\label{thm:A}
Among all central $m$-dimensional sections of $\Delta_n$,
\[
 \max_F\vol_m(\Delta_n\cap F)=\frac{1}{m!}\sqrt{\frac{n+1}{d+1}}.
\]
Equality holds precisely when $F$ is spanned by $m$ vertices and the
centroid of the opposite $d$-face. Equivalently, $F$ is given in
$\operatorname{aff}\Delta_n$ by $x_i=x_j$ for all $i,j\in J$, for some
set $J$ of $d+1$ indices.
\end{theorem}

Dirksen conjectured this maximum and proved the bound under the additional
hypothesis $\operatorname{dist}(e_j,F)^2\le d/(d+1)$ for every vertex
\cite[Theorem~4 and \S4]{Dirksen}. See also \cite[Theorem~21]{NT}.
The hyperplane case is due to Webb \cite{Webb}. Myroshnychenko, Tang,
Tatarko and Tkocz \cite{MTTT} proved a stability estimate of optimal order in that case.

To estimate the volume of a section, we project the uniform probability
measure on the simplex onto the normal space of the section. The density
of this marginal at its barycenter is the ratio of the section volume to
the volume of the simplex. Once we translate the barycenter to the origin,
matching first moments on each ray gives a Ball body with centroid at
the origin. The two adjacent radial moments compare the mass and second
moments of the density with those of a function whose level sets are
dilates of this body. The simplex inequality for isotropic constants from
the preprint \cite[Theorem~1.1]{OpenAI} then gives a sharp upper bound
for central sections of arbitrary convex bodies.

We also prove a sharp lower bound for the density at the barycenter
and give a planar counterexample to a functional slicing conjecture of
Fradelizi and Mar\'in Sola \cite[Conjecture~3(ii)]{FMS}.
Neither argument requires the simplex inequality.
For the regular simplex we prove a linear stability estimate in each
fixed codimension and determine the maximal section volume at prescribed
distances close to the centroid.

\section{Density at the barycenter}

Let $f$ be a probability density on $\R^d$ with barycenter $b$ and finite,
positive definite covariance matrix $\Sigma$. We call $f$ \emph{$s$-concave}
if $\{f>0\}$ is convex and, on this set, $f^s$ is concave for $s>0$,
$\log f$ is concave for $s=0$, or $f^s$ is convex for $s<0$.
Such a density is continuous in the interior of its support. The barycenter
belongs to this interior, since a supporting hyperplane through $b$ would
carry all the mass. We consider the affine invariant
\[
 D(f)=f(b)\sqrt{\det\Sigma}.
\]
For a convex body $K$ with $0\in\operatorname{int}K$, let $p_K$ denote its
Minkowski functional. We use the notation
\[
 p_K(x)=\inf\{r>0:x\in rK\},\qquad
 w_s(t)=
 \begin{cases}
 (1-st)_+^{1/s},&s>0,\\
 e^{-t},&s=0,\\
 (1-st)^{1/s},&s<0
 \end{cases}
 \quad(t\ge0).
\]

\begin{theorem}\label{thm:B}
If $s>-1/(d+2)$, every $s$-concave probability density as above satisfies
\begin{equation}\label{eq:upper}
 D(f)\le U_{d,s}:=
 \frac{\prod_{j=1}^{d}(1+js)}
 {\sqrt{d+1}\big[(1+(d+1)s)(1+(d+2)s)\big]^{d/2}} .
\end{equation}
Equality holds if and only if $f(x)=Cw_s(p_K(x-b))$ almost everywhere,
where $K$ is a $d$-simplex with centroid at the origin and $C$ is the
normalizing constant.
\end{theorem}

\begin{theorem}\label{thm:C}
Let $\kappa_d$ be the volume of the Euclidean unit ball in $\R^d$.
If $f$ is log-concave, then
\begin{equation}\label{eq:logbounds}
 \frac{1}{\kappa_d(d+2)^{d/2}}\le D(f)\le \frac{1}{\sqrt{d+1}} .
\end{equation}
Equality on the left characterizes uniform distributions on ellipsoids.
Equality on the right is characterized by Theorem~\ref{thm:B} with $s=0$.
\end{theorem}

For $s>0$, every $s$-concave density is log-concave, and uniform densities
on ellipsoids are $s$-concave. Thus the lower bound in \eqref{eq:logbounds} remains sharp
in this class. For $d=1$, both bounds in \eqref{eq:logbounds} follow from
Fradelizi \cite[Theorem~8]{Fradelizi}.

We use the following simplex inequality \cite[Theorem~1.1]{OpenAI}.
If $\Sigma_K$ is the covariance matrix of the uniform probability measure
on a convex body $K\subset\R^d$, then its isotropic constant $L_K$ satisfies
\begin{equation}\label{eq:simplex}
 L_K^d:=\frac{\sqrt{\det\Sigma_K}}{|K|}
 \le\frac{d!}{(d+1)^{(d+1)/2}(d+2)^{d/2}} .
\end{equation}
Equality holds if and only if $K$ is a simplex.

\section{A Ball body of order \texorpdfstring{$d+1$}{d+1}}

Fix $s>-1/(d+2)$. On the interval where $w_s>0$,
$((1-st)w_s(t))'=-(1+s)w_s(t)$. With $C_0=1$, integration by parts
gives $(1+js)C_j=jC_{j-1}$ for the moments
\begin{equation}\label{eq:moments}
 C_j:=j\int_0^\infty t^{j-1}w_s(t)\dd t
 =\frac{j!}{\prod_{i=1}^{j}(1+is)}
 \qquad(1\le j\le d+2).
\end{equation}
For the construction we take the origin in the interior of the
support of $f$, allowing $b\ne0$. Put $h=f/f(0)$ and $p=d+1$. For
$u\in S^{d-1}$ set
\begin{equation}\label{eq:ball}
 \rho(u)^p=\frac{p}{C_p}\int_0^\infty t^{p-1}h(tu)\dd t,\qquad
 K=\{ru:u\in S^{d-1},\ 0\le r\le\rho(u)\}.
\end{equation}
Up to dilation, $K$ is the Ball body of order $p$ associated with $h$.
Its convexity follows from the Ball--Bobkov theorem
\cite[Theorem~3.1]{CFPP}. We give the argument for this range of $s$.

There is a ball $B_0$ about the origin on which $h\ge1/2$.
The convex set $\{h\ge1/2\}$ has finite volume and nonempty interior,
so it lies in an open ball of radius $R$ about the origin. On $\{h>0\}$,
the function
\[
 V=(1-h^s)/s\quad(s\ne0),\qquad V=-\log h\quad(s=0)
\]
is convex and vanishes at the origin. Thus $V(tu)/t$ is nondecreasing
along each ray. If $t\ge R$ and $h(tu)>0$, then $0<h(Ru)<1/2$, so
$V(tu)\ge tV(Ru)/R\ge a_0t$ for a constant $a_0>0$ independent of $u$.
It follows that the support is bounded for $s>0$. For $s=0$ we get
$h(tu)\le e^{-a_0t}$ for $t\ge R$, and for $s<0$ we get
$h(tu)=O(t^{1/s})$ uniformly in $u$.

The function $h$ is bounded as well. Suppose $h(x)=H>1$.
For $s\ge0$, log-concavity gives $h\ge\sqrt{H/2}$ on $(x+B_0)/2$.
For $s<0$, convexity gives $h^s\le (1+2^{-s})H^s$ on
$(1-H^s)x+H^sB_0$. The integral over this ball is at least
$(1+2^{-s})^{1/s}|B_0|H^{1+ds}$. Since $1+ds>0$, integrability
bounds $H$ in either case. These estimates and \eqref{eq:ball} bound $\rho$ above
and away from zero.

Take $x=\rho(u)u$ and $y=\rho(v)v$ with $u,v\in S^{d-1}$, and let
$z=\lambda x+(1-\lambda)y$, $0<\lambda<1$. By \eqref{eq:ball},
\[
 \int_0^\infty t^{p-1}h(tx)\dd t
 =\int_0^\infty t^{p-1}h(ty)\dd t=J:=C_p/p.
\]
Let $a(r),b(r)$ be the inverses of the two cumulative integrals
normalized by $J$, for $0<r<1$. On each ray the integrand is continuous and
strictly positive between the origin and the end of the support. Hence
\[
 a^{p-1}h(ax)a'=b^{p-1}h(by)b'=J.
\]
Write
\[
 c=(\lambda/a+(1-\lambda)/b)^{-1},\qquad
 \alpha=\lambda c/a,\qquad \beta=(1-\lambda)c/b .
\]
Then $\alpha+\beta=1$, $c=\alpha a+\beta b$, $cz=\alpha ax+\beta by$
and $c'/c=\alpha a'/a+\beta b'/b$.
By monotonicity of power means, $s\ge-1/(p+1)$ implies that
$h^{-1/(p+1)}$ is convex on $\{h>0\}$. Put
$A=h(ax)^{-1/(p+1)}$ and $B=h(by)^{-1/(p+1)}$.
Convexity and H\"older's inequality yield
\[
 \frac{c^{p-1}h(cz)c'}{J}
 \ge \frac{c^p}{(\alpha A+\beta B)^{p+1}}
   \left(\frac{\alpha A^{p+1}}{a^p}+\frac{\beta B^{p+1}}{b^p}\right)\ge1 .
\]
Since $c'>0$ and $c(0+)=0$, integrating in $r$ and substituting $t=c(r)$
gives $\int_0^\infty t^{p-1}h(tz)\dd t\ge J$. For $z\ne0$, this means
$z\in K$ by \eqref{eq:ball}, and $0\in K$ by definition. A convex combination of
points on $[0,x]$ and $[0,y]$ is of the form $tw$ with $0\le t\le1$ and $w\in[x,y]$. Hence $K$ is convex. Its gauge is finite and sublinear,
thus continuous. The radial bounds and $K=\{p_K\le1\}$ show that $K$ is
a convex body.

\section{Comparison of adjacent radial moments}

Set $g(x)=w_s(p_K(x))$. The choice $p=d+1$ in \eqref{eq:ball} gives
\[
 \int_0^\infty t^d(h-g)(tu)\dd t=0
 \qquad (u\in S^{d-1}).
\]
On the interval where $h(tu)>0$, the sign of $h(tu)-g(tu)$ is determined
by comparing $V(tu)/t$ with $1/\rho(u)$. The difference is nonnegative
when the former is smaller, and nonpositive when it is larger.
Beyond that interval $h=0$. Thus the difference can only change sign
from positive to negative. If the difference is nonzero on a set of positive measure on
the ray, the moment identity forces both signs to occur. They are separated
by some $0<t_0<\infty$. Multiplying $t^d(h-g)(tu)$ by $1/t-1/t_0$ and by
$t-t_0$ in turn and integrating gives
\[
 \int_0^\infty t^{d-1}(h-g)(tu)\dd t\ge0,\qquad
 \int_0^\infty t^{d+1}(h-g)(tu)\dd t\le0 .
\]
Both inequalities are strict unless $h=g$ almost everywhere on the ray.

For a homogeneous polynomial $P$ of degree $j=0,1,2$, polar integration gives
\[
 \int_{\R^d}P(x)g(x)\dd x=C_{d+j}\int_K P(x)\dd x.
\]
Let $M=\int_{\R^d}h$ and $\lambda_0=C_d|K|/M$.
Integrating the radial comparisons over the sphere yields
\[
 \begin{aligned}
 &0<\lambda_0\le1,\qquad
 \int_{\R^d}xh(x)\dd x=C_{d+1}\int_K x\dd x,\\
 &\int_{\R^d}xx^\top h(x)\dd x\preceq C_{d+2}\int_K xx^\top\dd x .
 \end{aligned}
\]
Here $\preceq$ denotes the positive semidefinite order. The last comparison
follows by testing against squares of linear functionals. If $\lambda_0=1$,
the mass comparison is an equality on almost every ray, so $h=g$ almost
everywhere.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Translate the barycenter to the origin. The moment comparisons give
\begin{equation}\label{eq:covariance}
 0<\lambda_0\le1,\qquad \int_K x\dd x=0,\qquad
 \Sigma\preceq\lambda_0\frac{C_{d+2}}{C_d}\Sigma_K .
\end{equation}
Taking determinants and using $f(0)=M^{-1}=\lambda_0/(C_d|K|)$, we get
\begin{equation}\label{eq:det}
 D(f)\le\lambda_0^{1+d/2}
 \frac{(C_{d+2}/C_d)^{d/2}}{C_d}L_K^d
 \le U_{d,s}.
\end{equation}
The second inequality follows from \eqref{eq:simplex}, \eqref{eq:moments} and
\[
 \frac{C_{d+2}}{C_d}
  =\frac{(d+1)(d+2)}{(1+(d+1)s)(1+(d+2)s)} .
\]
Equality forces $\lambda_0=1$ and equality in \eqref{eq:simplex}. Thus $h=g$ almost
everywhere and $K$ is a simplex. Conversely, if $K$ is a simplex with
centroid at the origin, then $w_s(p_K)$ is $s$-concave. The integral
formula for homogeneous polynomials shows that its normalized density
is centered and gives equality in \eqref{eq:covariance} and \eqref{eq:det}.
\end{proof}

\section{The lower bound for log-concave densities}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
The upper bound is Theorem~\ref{thm:B} with $s=0$. For the lower bound, by affine
invariance we may take $b=0$ and $\Sigma=\Id$. A supporting affine function
for $\log f$ at the origin gives, after a rotation,
$f(x)\le f(0)e^{tx_1}$ for some $t\ge0$. Put $R^2=d+2$ and define
\[
 I(t,\beta)=\int_{\R^d}(R^2-|x|^2-2\beta x_1)_+e^{tx_1}\dd x .
\]
The integral of the quadratic polynomial against $f$ is $R^2-d=2$ for
every $\beta$. Taking the positive part and applying the bound on $f$ gives
\begin{equation}\label{eq:lower}
              2\le f(0)J(t),\qquad J(t)=\inf_{\beta\in\R}I(t,\beta).
\end{equation}

The integrand is convex in $\beta$. The positive root
$\sqrt{R^2+\beta^2}-\beta$ on the first coordinate axis is strictly
decreasing in $\beta$. For two distinct parameters the polynomials
therefore have opposite signs on an open set, so $I$ is strictly convex
in $\beta$. Integrating over the region
$\beta x_1<0$, $1\le |x_1|\le2$, $|x-x_1e_1|\le1$ shows that $I$ tends
to infinity as $|\beta|\to\infty$, uniformly for $t$ in compact intervals.
Hence there is a unique minimizer $\beta(t)$, and it varies continuously
with $t$ by uniform coercivity and continuity of $I$.

On a compact parameter set the integrands have a common bounded support.
The zero set of the polynomial is a sphere of measure zero. Dominated
convergence thus gives continuous first derivatives of $I$.
Writing $\beta=\beta(t)$ and $\beta_\varepsilon=\beta(t+\varepsilon)$, we have
\[
 \begin{aligned}
 I(t+\varepsilon,\beta_\varepsilon)-I(t,\beta_\varepsilon) &\le J(t+\varepsilon)-J(t)\\
 &\le I(t+\varepsilon,\beta)-I(t,\beta).
 \end{aligned}
\]
It follows that $J'(t)=\partial_t I(t,\beta(t))$.

Set $D^2=R^2+\beta^2$ and change variables to $u=x+\beta e_1$.
On $|u|<D$ consider the probability density $e^{t(u_1-\beta)}/Z$,
where $Z$ is the normalizing integral. Write $U=u_1$. The equation
$\partial_\beta I=-2Z(\E U-\beta)=0$ gives $\E U=\beta$.
Conditionally on $U$, the remaining coordinates are uniform in the
$(d-1)$-ball of radius $\sqrt{D^2-U^2}$, with mean squared norm
$(d-1)(D^2-U^2)/(d+1)$. Therefore
\[
 \begin{aligned}
 \frac{J'(t)}{Z}
 &=\E[(U-\beta)(D^2-|u|^2)]\\
 &=\frac{2}{d+1}\E[(U-\beta)(D^2-U^2)]
 =-\frac{2}{d+1}\Cov(U,U^2).
 \end{aligned}
\]
The same formula holds directly for $d=1$. For an independent copy $U'$,
\[
 2\Cov(U,U^2)=\E[(U-U')^2(U+U')].
\]
The density of $U$ is proportional to $e^{tv}(D^2-v^2)^{(d-1)/2}$ on
$(-D,D)$. Pairing $(v,v')$ with $(-v,-v')$ in the double integral leaves
the factor $(v-v')^2(v+v')\sinh(t(v+v'))$ times a positive weight.
For $t>0$ this is positive almost everywhere. Thus $J'(t)<0$.

By symmetry $\beta(0)=0$, and radial integration gives
$J(0)=2\kappa_dR^d$. Now \eqref{eq:lower} gives the lower bound.
Equality forces $t=0$. Taking $\beta=0$ in \eqref{eq:lower}, we must have equality both
in passing to the positive part and in bounding $f$ by $f(0)$. Hence $f$
vanishes outside the ball of radius $R$ and is constant inside, up to null
sets. Conversely, the uniform law on this ball has covariance $\Id$ and
attains the bound. Affine invariance gives all ellipsoids.
\end{proof}

\section{Central sections of convex bodies}

Let $Q\subset\R^n$ be a convex body with centroid at the origin and let
$E$ be a $d$-dimensional subspace, $1\le d<n$. Put $m=n-d$.
For $X$ uniform on $Q$, let $\Sigma_E=\Cov(P_E X)$, viewed as an operator
on $E$, where $P_E$ denotes orthogonal projection. Write
\[
 S=P_EQ,\qquad Q_z=\{y\in E^\perp:z+y\in Q\}\quad(z\in S).
\]

\begin{theorem}\label{thm:D}
For every such $Q$ and $E$,
\begin{equation}\label{eq:section}
 \frac{1}{\kappa_d(d+2)^{d/2}}
 \le\frac{|Q_0|}{|Q|}\sqrt{\det\Sigma_E}
 \le\frac{n!}{m!\sqrt{d+1}\,[(n+1)(n+2)]^{d/2}} .
\end{equation}
Both constants are sharp for every pair $n,d$. Equality on the left
holds precisely when $P_EX$ is uniform on an ellipsoid.
Equality on the right holds precisely when $S$ is a simplex with centroid
at the origin and
\begin{equation}\label{eq:profile}
 |Q_z|=(1-p_S(z))^m |Q_0|\qquad(z\in\operatorname{int}S).
\end{equation}
\end{theorem}

For $d=1$, these bounds are due to Fradelizi \cite[Theorem~1]{Fradelizi}.

\begin{proof}
By Fubini's theorem the density of $P_EX$ is $f(z)=|Q_z|/|Q|$ on $S$,
and its barycenter is the origin. Convexity of $Q$ and the
Brunn--Minkowski inequality imply that $f^{1/m}$ is concave on $S$.
At $s=1/m$ the factors in \eqref{eq:upper} satisfy
\[
 \prod_{j=1}^d(1+j/m)=\frac{n!}{m!m^d},\qquad
 (1+(d+1)/m)(1+(d+2)/m)=\frac{(n+1)(n+2)}{m^2}.
\]
Theorems~\ref{thm:B} and~\ref{thm:C} give \eqref{eq:section} and the characterization of equality on the left.
In the case of equality on the right, the simplex $K$ in Theorem~\ref{thm:B} satisfies
$S=mK$ by comparison of supports. Hence $p_S=p_K/m$, and continuity
in the interior gives \eqref{eq:profile}. Conversely, \eqref{eq:profile} for such an $S$ gives the
density in the equality case of Theorem~\ref{thm:B}.
A product of a centered ball in $E$ with a centered convex body in
$E^\perp$ attains the lower bound. The sections of the regular simplex
constructed below attain the upper bound.
\end{proof}

We give a geometric description of \eqref{eq:profile} that also applies to the
noncentral sections considered later. Here $Q$ is any convex body such
that $S=P_EQ$ is a simplex with $0\in\operatorname{int}S$.
Let $v_1,\ldots,v_{d+1}$ be its vertices and $\theta_i>0$ the barycentric
coordinates of the origin, so $\sum_i\theta_i=1$ and $\sum_i\theta_i v_i=0$.
Choose $w_i\in Q_{v_i}$ and set $B=Q_0$. Then \eqref{eq:profile} is equivalent to
\begin{equation}\label{eq:hull}
 Q=\conv\big(B\cup\{v_i+w_i:1\le i\le d+1\}\big),
 \qquad \bar w=\sum_i\theta_i w_i\in B .
\end{equation}
In the upper equality case of Theorem~\ref{thm:D}, $\theta_i=1/(d+1)$.

Indeed, for $z\in S$ let $t=p_S(z)$. If $z\ne0$, multiply the barycentric
coordinates of the boundary point $z/t$ by $t$ to obtain
\[
 z=\sum_i\lambda_i v_i,\qquad
 \lambda_i\ge0,\qquad \sum_i\lambda_i=t,\qquad \min_i\lambda_i=0 .
\]
For $z=0$ take all $\lambda_i=0$. Convexity gives $\bar w\in B$ and
\[
 (1-t)B+\sum_i\lambda_i w_i\subset Q_z .
\]
Since $0\in\operatorname{int} S=P_E(\operatorname{int}Q)$, $B$ has nonempty
interior in $E^\perp$. Under \eqref{eq:profile}, for $t<1$ the two sides are convex
bodies of equal $m$-volume, so they coincide. Thus the convex hull in
\eqref{eq:hull} contains every point of $Q$ projecting into the interior of $S$.
Each remaining point is a limit of such points along a segment joining it
to a point of $B$. The convex hull is compact, proving \eqref{eq:hull}.

Conversely, suppose \eqref{eq:hull} holds. For $y\in Q_z$ there exist $y_0\in B$ and
$\gamma_i\ge0$ with $\sum_i\gamma_i\le1$ such that
\[
 z=\sum_i\gamma_i v_i,\qquad
 y=(1-\textstyle\sum_i\gamma_i)y_0+\sum_i\gamma_i w_i .
\]
The matrix with columns $v_i$ has kernel spanned by $\theta=(\theta_i)$.
Thus $\gamma_i=\lambda_i+r\theta_i$ for some $r$. Since one $\lambda_i$
vanishes and $\sum_i\gamma_i=t+r\le1$, we have $0\le r\le1-t$. Hence
\[
 y=(1-t-r)y_0+r\bar w+\sum_i\lambda_i w_i
 \in (1-t)B+\sum_i\lambda_i w_i .
\]
This proves equality in the inclusion for every $z\in S$, giving \eqref{eq:profile}
and, in particular, $Q_{v_i}=\{w_i\}$.

\section{Maximal central sections of the regular simplex}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Take $c$ as the origin in $\operatorname{aff}\Delta_n$, and let
$E\subset\one^\perp$ be the $d$-dimensional normal space of $F$ in this
affine hull. For $X$ uniform on $\Delta_n$,
\[
 |\Delta_n|=\frac{\sqrt{n+1}}{n!},\qquad
 \Cov(X)|_{\one^\perp}=\frac{\Id}{(n+1)(n+2)} .
\]
The Gram matrix of the edges at a vertex is $\Id_n+\one\one^\top$, giving
the volume. Sections parallel to a facet are homothetic, so $X_i$ has
density $n(1-u)^{n-1}$ on $(0,1)$. Integrating for $\E X_i^2$ and using
symmetry and $\sum_j X_j=1$ gives
\[
 \E X_iX_j=\frac{1+\one_{\{i=j\}}}{(n+1)(n+2)},
\]
which yields the covariance formula.

Applying \eqref{eq:section} to $Q=\Delta_n-c$ gives
\[
 |\Delta_n\cap F|\le\frac{\sqrt{n+1}}{m!\sqrt{d+1}} .
\]
Choose a set $J$ of $d+1$ indices and impose $x_i=x_j$ for $i,j\in J$.
The resulting section is the convex hull of the remaining $m$ vertices
and $v=\sum_{j\in J}e_j/(d+1)$. The Gram matrix of its edges at $v$ is
$\Id_m+\one\one^\top/(d+1)$, of determinant $1+m/(d+1)$. This gives the
claimed volume.

Suppose equality holds. By \eqref{eq:hull}, each extreme point of $Q$ belongs to
$Q_0$ or is one of the $d+1$ points $v_i+w_i$. Each of these points is
extreme in $Q$ since it is the unique point projecting to the extreme
point $v_i$ of $S$. Thus $F$ contains exactly $m$ original vertices.
They are affinely independent together with $c$, which has strictly
positive entries in the remaining coordinates. The plane they span with
$c$ is precisely the one on which these $d+1$ coordinates agree.
\end{proof}

For $m=n-1$ the maximizing section contains $n-1$ vertices and the midpoint
of the opposite edge, as in Webb's theorem. For $m=1$ the longest central
chord joins a vertex to the centroid of the opposite facet and has length
$\sqrt{(n+1)/n}$. In a regular tetrahedron of edge length $\sqrt2$, the
longest central chord has length $2/\sqrt3$ and the largest central plane
section has area $1/\sqrt2$.

\section{A counterexample to a functional slicing conjecture}

For an integrable log-concave function $h$ with positive integral and
barycenter at the origin, Fradelizi and Mar\'in Sola \cite[\S3]{FMS}
consider the functional isotropic constant
\[
 \widetilde L_h=\left(\frac{h(0)}{\int h}\right)^{1/d}
                 (\det\Cov(h))^{1/(2d)},
\]
where the covariance is taken after normalization. This definition uses
the value at the barycenter. The other two constants in \cite{FMS} use
the supremum and the entropy. Conjecture~3(ii) in \cite{FMS} proposes
$\widetilde L_h\le1/\sqrt2$, with comparison function
$\exp(-\sum_i|x_i|)$.

Consider the triangle $K=\conv\{(1,0),(0,1),(-1,-1)\}$ and put
\[
 h(x,y)=\exp\!\big(-\max\{x+y,\ y-2x,\ x-2y\}\big).
\]
The three linear forms in the maximum define the supporting lines of
the edges at level $1$. Thus $h=e^{-p_K}$ is log-concave. Since
$\{p_K\le t\}=tK$, for every homogeneous polynomial $P$ of degree $j$,
\[
 \int_{\R^2}P(x)e^{-p_K(x)}\dd x
 =\int_0^\infty e^{-t}t^{2+j}\dd t\int_K P
 =(2+j)!\int_K P .
\]
The triangle has area $3/2$ and its vertices sum to zero. Hence $\int h=3$,
$h(0)=1$ and the barycenter is the origin. The second moments of the
barycentric coordinates give
\[
 \Sigma_K=\frac1{12}\begin{pmatrix}2&1\\1&2\end{pmatrix},
 \qquad \Cov(h)=12\Sigma_K,\qquad
 \widetilde L_h^2=\frac{\sqrt3}{3}.
\]
It follows that $\widetilde L_h=3^{-1/4}>2^{-1/2}$.

In general, $\widetilde L_h^d=D(h/\int h)$. By Theorem~\ref{thm:B} with $s=0$,
\[
 \sup_h\widetilde L_h=(d+1)^{-1/(2d)} .
\]
Equality holds precisely for $h=Ce^{-p_K}$ almost everywhere, where $C>0$
and $K$ is a simplex with centroid at the origin. Since $2^d>d+1$ for
$d\ge2$, the proposed bound fails in every such dimension.
These simplices lack central symmetry, so their extremal functions lie
outside the even class of \cite[Conjecture~4]{FMS}.

\section{Stability in fixed codimension}

Put $N=n+1$ and $q=d+1$. For each $q$-element subset $J$ of
$\{1,\ldots,N\}$, let
\[
 E_J=\{x\in\R^N:\ x_i=0\ (i\notin J),\ \textstyle\sum_{i\in J}x_i=0\}.
\]
These are precisely the normal spaces of the maximizing sections in
Theorem~\ref{thm:A}. Let $E\subset\one^\perp$ be the normal space of a central
section $\Delta_n\cap F$ in the affine hull of $\Delta_n$.
Write $P_E$ and $P_J$ for the orthogonal projections onto $E$
and $E_J$, respectively. Set
\[
 h_J=\frac{\norm{P_E-P_J}_{\HS}}{\sqrt2},\qquad
 h=\min_{|J|=q}h_J,\qquad
 V=\frac{m!\sqrt q}{\sqrt N}|\Delta_n\cap F|,
\]
where $\norm{\cdot}_{\HS}$ denotes the Hilbert--Schmidt norm.
By Theorem~\ref{thm:A}, $1-V$ is the relative volume deficit.

\begin{theorem}\label{thm:E}
For each $d\ge1$ there are constants $0<c_d\le C_d'<\infty$
such that every central section of $\Delta_n$ of codimension $d$,
in every dimension $n>d$, satisfies
\begin{equation}\label{eq:stability}
                       c_d h\le1-V\le C_d'h .
\end{equation}
\end{theorem}

Myroshnychenko, Tang, Tatarko and Tkocz \cite[Theorems~1 and~2]{MTTT}
proved linear stability in codimension one and a Lipschitz estimate for
the volumes of central sections of isotropic convex bodies. The latter
also gives the upper bound in \eqref{eq:stability}. Indeed, after centering and scaling
to volume one, the regular simplex is isotropic and its largest central
$m$-dimensional section has volume
\[
 \frac{(n!)^{m/n}(n+1)^{d/(2n)}}{m!\sqrt q}\ge\frac{1}{\sqrt q},
\]
since $(k!)^{1/k}$ increases with $k$. The local argument below
gives both estimates near the maximizers.

\begin{proof}
Let $A=[a_1,\ldots,a_N]$ be a $d\times N$ matrix whose rows form
an orthonormal basis of $E$. Let $T=(T_1,\ldots,T_N)^\top$ have
independent standard exponential coordinates. Since $A\one=0$ and
$AA^\top=\Id$, we have
\[
             Y=AT=\sum_i a_i(T_i-1),\qquad \Cov(Y)=\Id .
\]
By Pr\'ekopa's theorem \cite{Prekopa}, $Y$ has a log-concave
density $f_A$. Put $S=\sum_i T_i$ and $X=T/S$.
The map from $(S,X_1,\ldots,X_{N-1})$ to $T$ has absolute Jacobian
$S^{N-1}$. Thus $X$ is uniform on $\Delta_n$ and independent of
$S\sim\Gamma(N,1)$. Since $A$ restricts to an isometry on $E$,
the density of $AX$ at the origin is $|\Delta_n\cap F|/|\Delta_n|$.
This density is bounded and continuous at the origin. As $Y=SAX$ and
$\E S^{-d}=\Gamma(N-d)/\Gamma(N)=m!/n!$, conditioning on $S$ and
applying dominated convergence gives
\begin{equation}\label{eq:exponential}
 f_A(0)=\frac{|\Delta_n\cap F|}{|\Delta_n|}\E S^{-d}
       =\frac{m!}{\sqrt N}|\Delta_n\cap F|,\qquad V=\sqrt q\,f_A(0).
\end{equation}

\smallskip
\noindent\emph{Near a maximizing section.}
For an arbitrary $J$, permute the columns so that $J=\{1,\ldots,q\}$.
Let $P$ be the orthogonal projection of $\R^q$ onto $H=\one^\perp$
and let $B:H\to\R^d$ be the restriction of $[a_1,\ldots,a_q]$ to $H$.
Set
\[
 b=\sum_{i\le q}a_i,\qquad W=\sum_{i>q}a_i(T_i-1),\qquad
 R=\sum_{i>q}a_ia_i^\top .
\]
Since $P_E=A^\top A$ and $BB^\top=AP_JA^\top$,
\begin{equation}\label{eq:distance}
 BB^\top=\Id-R-bb^\top/q,\qquad
 h_J^2=d-\tr(P_E P_J)=\tr R+|b|^2/q .
\end{equation}
Now choose $J$ with $h_J=h$. The positive semidefinite matrix
$R+bb^\top/q$ has trace $h^2$. For $h<1$, the singular values of
$B$ therefore lie in $[\sqrt{1-h^2},1]$. For sufficiently small $h$,
$B$ is invertible and
\[
 |\det B|^{-1}=1+O_d(h^2),\qquad
 \max_i |(B^{-1}b)_i|\le\frac{\sqrt q\,h}{\sqrt{1-h^2}}\le\frac12 .
\]
We compute determinants in orthonormal bases.

Write $T^{(q)}=(T_1,\ldots,T_q)^\top=z+s\one$ with $z\in H$.
Since $|\one|=\sqrt q$, the joint density of $(z,s)$ with respect
to $\dd z\dd s$ is
\[
             \sqrt q\, e^{-qs}\one_{\{s+z_i\ge0,\ 1\le i\le q\}} .
\]
Integrating in $s$, we find that $PT^{(q)}$ has density on $H$
given by
\[
 q^{-1/2}\exp(q\min_i z_i)=q^{-1/2}e^{-p_{K_0}(z)},\qquad
 K_0=\conv\{Pe_i:1\le i\le q\}.
\]
Indeed, $K_0=\{z\in H:z_i\ge-1/q,\ 1\le i\le q\}$.

Condition on $W$ and write $Y=Bz+b(s-1)+W$. To compute the density
at zero, substitute $z=-B^{-1}(b(s-1)+W)$. The constraints
$s+z_i\ge0$ then reduce to $s\ge L$. Integrating in $s$ and
using \eqref{eq:exponential} gives
\begin{equation}\label{eq:local}
 V=|\det B|^{-1}\E e^{-qL},\qquad
 L=\max_{i\le q}\frac{(B^{-1}(W-b))_i}{1-(B^{-1}b)_i}.
\end{equation}
The numerators sum to zero and the denominators are positive, so $L\ge0$.
At $y\in\R^d$ the same calculation replaces $W$ by $W-y$.
Dominated convergence thus gives a continuous version of the density.

For $u\in H$, put $M=\max_i u_i$. Then
\[
 |u|^2+qM^2=\sum_i(M-u_i)^2\le(qM)^2,
 \qquad M\ge |u|/\sqrt{q(q-1)} .
\]
By the bounds on the singular values of $B$ and the denominators in
\eqref{eq:local}, $L\asymp_d |W-b|$, with comparison constants depending only on
$d$. Independence and $\E(T_i-1)^4=9$ give
\[
 \E|W|^4=(\tr R)^2+2\tr(R^2)+6\sum_{i>q}|a_i|^4\le9(\tr R)^2 .
\]
Let $Z=|W-b|$. By \eqref{eq:distance} and $(x+y)^4\le8(x^4+y^4)$,
\[
 h^2\le\E Z^2=\tr R+|b|^2\le qh^2,\qquad
 \E Z^4\le72(\E Z^2)^2 .
\]
For $h>0$, H\"older's inequality yields
\[
 \frac{(\E Z^2)^{3/2}}{(\E Z^4)^{1/2}}\le \E Z\le(\E Z^2)^{1/2}.
\]
Consequently $\E L\asymp_d h$ and $\E L^2=O_d(h^2)$.
Applying $0\le e^{-x}-1+x\le x^2/2$ for $x\ge0$ in \eqref{eq:local}, we obtain
\[
                   1-V=q\E L+O_d(h^2).
\]
This proves \eqref{eq:stability} for $0<h\le h_0$, where $h_0>0$ depends only on
$d$. If $h=0$, then $V=1$ by Theorem~\ref{thm:A}.

\smallskip
\noindent\emph{Away from the maximizing sections.}
Fix $d$ and suppose that $V\to1$ along a sequence of central sections
with $h\ge h_0$. Order the columns of each $A$ by nonincreasing norm
and append zero columns. Since $\sum_i|a_i|^2=d$, we may pass to a
subsequence on which $a_i\to\alpha_i$ for every $i$. As
$\E|Y|^2=d$, we may pass to a further subsequence on which $Y$
converges in distribution to $Y_*$. For a unit vector $u$, put
$x_i=t\langle u,a_i\rangle$. If $|t|\le1/2$, then
$\sum_i x_i^2=t^2$, so $|x_i|\le1/2$ and
\[
 \log \E e^{t\langle u,Y\rangle}
 =\sum_i(-x_i-\log(1-x_i))\le\sum_i x_i^2=t^2 .
\]
Taking $u=\pm e_j$ gives $\E e^{|Y|/(2\sqrt d)}\le2d e^{1/4}$.
Thus all mixed moments converge. In particular, $\E Y_*=0$ and
$\Cov(Y_*)=\Id$.

Let $C$ be the closed convex hull of the support of the law of $Y_*$.
The mean and covariance imply $0\in\operatorname{int} C$.
For each $x\in\operatorname{int} C$, finitely many points of the support
have a convex hull containing a ball about $x$. Indeed, take a simplex
in $C$ containing $x$ in its interior and approximate its vertices
by finite convex combinations of points of the support. A smaller ball
remains in the hull if we perturb each point within a sufficiently small
open neighborhood. Each such neighborhood has positive limiting mass.
By weak convergence, eventually each contains a point where $f_A$
exceeds a common positive constant. Log-concavity and a finite covering
argument give an eventual uniform positive lower bound for $f_A$ on
each compact subset of $\operatorname{int} C$.

Fix a ball on which $f_A\ge c_0>0$ along the tail of the sequence.
If $f_A$ takes the value $M$ at some point, it is at least
$\sqrt{Mc_0}$ on the set of midpoints of that point and the ball.
This set has fixed positive volume, so $f_A\le M_0$ uniformly on
$\R^d$. Weak convergence gives $\mathbb P(Y_*\in G)\le M_0|G|$
for every open set $G$. Hence the limiting law is absolutely continuous.
On each ball compactly contained in $\operatorname{int} C$, concavity
bounds the Lipschitz constant of $\log f_A$ in terms of its oscillation
on a slightly larger ball and the difference of the radii. By
Arzel\`a--Ascoli and a diagonal argument, a subsequence of $\log f_A$
converges locally uniformly in the interior to a concave function. Its
exponential is a density of the limiting law there. Extending it by zero
elsewhere gives a log-concave density $f_*$, since $\partial C$ has
measure zero. In particular,
\[
 f_*(0)=\lim f_A(0)=1/\sqrt q .
\]
By the equality case of Theorem~\ref{thm:B} with $s=0$, $f_*$ is proportional
to $e^{-p_K}$ for a simplex $K$ with centroid zero. A linear
isomorphism $U:H\to\R^d$ taking $K_0$ onto $K$ carries the law of
$PT^{(q)}$ to that of $Y_*$. Both covariance operators are identities
on their respective spaces, so $U$ is an isometry.

For $k=3,4,6$, expanding the log moment generating function at zero
gives the $k$th cumulant tensor of $Y$ as
$(k-1)!\sum_i a_i^{\otimes k}$. Cumulants are polynomials in moments,
so these tensors converge to the corresponding cumulant tensors of $Y_*$.
Since the columns are ordered by norm,
\[
 \sum_{i>M}|a_i|^k\le d\bigl(d/(M+1)\bigr)^{(k-2)/2}.
\]
We can thus pass to the limit term by term and obtain
\[
 \sum_i \alpha_i^{\otimes k}=\sum_{i=1}^q (UPe_i)^{\otimes k}.
\]
The vectors $UPe_i$ sum to zero and have common length $r=\sqrt{d/q}$.
Contracting one, two and three pairs of indices for $k=3,4,6$,
respectively, gives
\[
 \sum_i|\alpha_i|^2\alpha_i=0,\qquad
 \sum_i|\alpha_i|^4=dr^2,\qquad \sum_i|\alpha_i|^6=dr^4 .
\]
Fatou's lemma gives $\sum_i|\alpha_i|^2\le d$. Hence
\[
 (dr^2)^2\le\Bigl(\sum_i|\alpha_i|^2\Bigr)dr^4\le d^2r^4 .
\]
Both inequalities are equalities. Equality in Cauchy--Schwarz forces
all nonzero $\alpha_i$ to have length $r$, so exactly $q$ are
nonzero and their sum is zero. Taking $J=\{1,\ldots,q\}$, we have
\[
 \tr R=d-\sum_{i\le q}|a_i|^2\longrightarrow0,\qquad
 b=\sum_{i\le q}a_i\longrightarrow0 .
\]
By \eqref{eq:distance}, $h\le h_J\to0$, contradicting $h\ge h_0$.
Thus $1-V$ is bounded below by a positive constant depending only on
$d$ whenever $h\ge h_0$. Together with $h\le\sqrt d$, $0\le V\le1$
and the local estimates, this proves \eqref{eq:stability}.
\end{proof}

\section{Noncentral sections near the centroid}

We first estimate a power-concave density near its barycenter. As before,
$n=m+d$ with $m,d\ge1$.

\begin{proposition}\label{prop:offset}
Let $f$ be a $1/m$-concave probability density on $\R^d$ with
covariance $\Id$ and with the origin in the interior of its support.
Let $b$ be its barycenter and put $\delta=|b|$ and $U=U_{d,1/m}$.
If $0\le\delta\le1/2$, then
\begin{equation}\label{eq:offset}
 f(0)\le \frac{U}{\sqrt{1-\dfrac{m\delta^2}{(d+1)(n+2)}}}.
\end{equation}
\end{proposition}

\begin{proof}
Apply \eqref{eq:moments} and \eqref{eq:ball} to $h=f/f(0)$, taking rays from the origin.
Let $\mu$ be the centroid of the resulting body $K$, and put
\[
 \tau=\frac{\int h}{C_d|K|}\ge1,\qquad
 \ell=\frac{C_{d+1}}{C_d},\qquad a=\frac{C_{d+2}}{C_d},
\]
\[
 r=\frac{a}{\ell^2}=1+\frac{m}{(d+1)(n+2)}\le\frac32 .
\]
The first-moment identity and the second-moment comparison give
\[
 b=\frac{\ell}{\tau}\mu,\qquad
 \Id+bb^\top\preceq\frac{a}{\tau}(\Sigma_K+\mu\mu^\top).
\]
Consequently,
\begin{equation}\label{eq:rankone}
 \begin{aligned}
 \Id&\preceq\frac{a}{\tau}\Sigma_K+(r\tau-1)bb^\top\\
    &=\frac{a}{\tau}\Bigl(\Sigma_K+
             \Bigl(1-\frac1{r\tau}\Bigr)\mu\mu^\top\Bigr).
 \end{aligned}
\end{equation}

We claim that $\mu^\top\Sigma_K^{-1}\mu\le d(d+2)$.
Let $Y$ be uniform on $K$, and let $Z$ be the point where the ray
from the origin through $Y$ meets $\partial K$. Write $Y=RZ$.
By homothety about the origin, for every Borel set $A\subset\partial K$
and $0\le v\le1$,
\[
 \Pr(R\le v,\,Z\in A)=v^d\Pr(Z\in A).
\]
Thus $R$ and $Z$ are independent, $\E R=d/(d+1)$, and
$\E R^2=d/(d+2)$. Since $\Cov(Z)\succeq0$,
\[
 \Sigma_K=\E R^2\,\Cov(Z)
   +\left(\frac{\E R^2}{(\E R)^2}-1\right)\mu\mu^\top
 \succeq \frac{\mu\mu^\top}{d(d+2)} .
\]
Conjugating by $\Sigma_K^{-1/2}$ proves the claim.

If $f(0)<U$, then \eqref{eq:offset} is strict. Suppose that $f(0)\ge U$.
By \eqref{eq:simplex}, \eqref{eq:moments}, and $f(0)=1/(\tau C_d|K|)$,
\[
 (a/\tau)^d\det\Sigma_K
 \le \tau^{-(d+2)}\bigl(U/f(0)\bigr)^2 .
\]
Taking determinants in the last line of \eqref{eq:rankone} and applying the matrix
determinant lemma, we obtain
\[
 1\le\frac{f(0)}U\le
 \tau^{-(d+2)/2}
 \sqrt{1+\Bigl(1-\frac1{r\tau}\Bigr)\mu^\top\Sigma_K^{-1}\mu}
 \le \frac{d+1}{\tau^{(d+2)/2}} .
\]
Hence $\tau\le(d+1)^{2/(d+2)}\le2$, since $(d+1)^2\le2^{d+2}$
holds for $d=1,2$ and follows by induction for $d\ge3$.
Now $(r\tau-1)\delta^2\le1/2$, so $\Id-(r\tau-1)bb^\top$ is positive
definite. Moving the rank-one term in the first line of \eqref{eq:rankone} to the left
and taking determinants gives
\[
 \left(\frac{f(0)}U\right)^2
 \le\frac{1}{\tau^{d+2}\bigl(1-(r\tau-1)\delta^2\bigr)} .
\]
On $1\le\tau\le2$, differentiating the denominator with respect to
$\tau$ and dividing by $\tau^{d+1}$ gives
\[
 (d+2)(1+\delta^2)-(d+3)r\tau\delta^2
 \ge d+2-\frac{2d+7}{4}>0 .
\]
Setting $\tau=1$ gives \eqref{eq:offset}. Equality forces $\tau=1$ and equality
in \eqref{eq:simplex}, so $K$ is a simplex. The equality case in the radial moment
comparison gives $h=w_{1/m}(p_K)$ almost everywhere.
\end{proof}

For hyperplane sections, Dirksen~\cite[Theorem~2]{Dirksen} gave the
maximum in \eqref{eq:maxoffset} and a maximizing direction for
$0\le t\le1/\sqrt{n(n+1)}$. Fang~\cite[Theorem~3]{Fang} determined
all maximizing directions in this range for $n\ge4$.

\begin{corollary}\label{cor:offset}
Let $F$ range over the affine $m$-planes in the affine hull of
$\Delta_n$ at distance $t$ from its centroid $c$.
If $\delta=\sqrt{(n+1)(n+2)}\,t\le1/2$, then
\begin{equation}\label{eq:maxoffset}
 \max_{\operatorname{dist}(F,c)=t}|\Delta_n\cap F|
 =\frac{1}{m!}\sqrt{\frac{n+1}{d+1-m\delta^2/(n+2)}} .
\end{equation}
The maximizing planes are precisely those spanned by $m$ vertices
of $\Delta_n$ and a point of the opposite face.
\end{corollary}

\begin{proof}
Let $E\subset\one^\perp$ be the normal space of $F$ and write
$F=c+z+(E^\perp\cap\one^\perp)$, where $z\in E$ and $|z|=t$.
Since $t<1/(n+1)$, all coordinates of $c+z$ are positive.
Thus $z$ lies in the interior of $P_E(\Delta_n-c)$.
Let $X$ be uniform on $\Delta_n$ and set
$\sigma=((n+1)(n+2))^{-1/2}$. The random vector
\[
 \frac{P_E(X-c)-z}{\sigma}
\]
has mean $-z/\sigma$ and covariance $\Id$. Its $1/m$-concave
density takes the value $\sigma^d|\Delta_n\cap F|/|\Delta_n|$
at the origin. Since $|z|/\sigma=\delta$, \eqref{eq:offset} gives the upper
bound in \eqref{eq:maxoffset}.

Choose $m$ vertices $e_i$, $i\in I$, and a point $x$ of the
opposite face $\conv\{e_j:j\notin I\}$. Let $F$ be their affine
hull. These $m+1$ points have pairwise disjoint coordinate supports,
so a point of $F$ has nonnegative coordinates if and only if its
barycentric coordinates with respect to these points are nonnegative.
Thus the section is their convex hull.
Put $u=|x|^2$. The edge vectors based at $x$ have Gram determinant
$1+mu$, and
\[
 \operatorname{dist}(0,F)^2
 =\min_{v\in\R}\left(\frac{(1-v)^2}{m}+v^2u\right)
 =\frac{u}{1+mu}.
\]
Indeed, for a fixed coefficient $v$ of $x$, the norm is least when
the other $m$ coefficients are equal. Since $c\perp\one^\perp$,
we have $t^2=\operatorname{dist}(0,F)^2-1/(n+1)$. Thus the volume and the normalized distance satisfy
\[
 |\Delta_n\cap F|=\frac{\sqrt{1+mu}}{m!},\qquad
 \delta^2=(n+2)\frac{(d+1)u-1}{1+mu}.
\]
As $x$ moves along a segment from the centroid of the opposite face
to one of its vertices, $u$ increases continuously from $1/(d+1)$
to $1$, and $\delta^2$ from zero to $(n+2)d/(m+1)>1$.
Eliminating $u$ gives \eqref{eq:maxoffset}.

Conversely, suppose that equality holds. By the equality conditions
in \eqref{eq:offset}, $S=P_E(\Delta_n-c)-z=m\sigma K$ is a simplex with the
origin in its interior. Continuity of the section volume on the
interior of the projection gives
\[
 |\Delta_n\cap(F+y)|=(1-p_S(y))^m|\Delta_n\cap F|
 \qquad (y\in\operatorname{int}S).
\]
Apply the convex hull representation \eqref{eq:hull} to $\Delta_n-c-z$.
Exactly one vertex of $\Delta_n$ lies over each vertex of $S$,
and the remaining $m$ vertices lie in $F$. Take the convex
combination of the first $d+1$ vertices with weights given by the
barycentric coordinates of the origin in $S$. The resulting point
$x$ lies both in $F$ and in the face opposite the remaining
$m$ vertices. Together with those vertices, $x$ spans $F$.
\end{proof}

\section*{Use of artificial intelligence}
GPT-6.3 Astra provided the proof. The authors revised and formalized it.

\end{document}